\documentclass[11pt]{amsart}
\usepackage{amssymb,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title[Maximum TSP in the Euclidean plane]{Maximum TSP in the Euclidean plane is strongly NP-hard}
\hypersetup{pdftitle={Maximum TSP in the Euclidean plane is strongly NP-hard},pdfauthor={Ian D'Ambrosio}}
\date{December 28, 2026}
\makeatletter
\@ifclassloaded{amsart}{%
  \author{Ian D'Ambrosio}
  \let\nth@setauthors\@setauthors
  \def\@setauthors{\nth@setauthors
    {\par\nobreak\smallskip\centering\normalfont\small Nth Research Collective\par}}
}{%
  \author{Ian D'Ambrosio\\ Nth Research Collective}
}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdfauthor={Ian D'Ambrosio}}}{}}
\makeatother
\begin{document}
\begin{abstract}
In 1999 Fekete asked how hard it is to find a longest tour of points in the Euclidean plane.
We prove strong NP-hardness, even for distinct integer points with polynomially bounded coordinates.
The same proof applies to longest Hamiltonian paths with prescribed or free endpoints.
We represent each vertex of a grid graph by a disk. Every pair intersects, but only grid neighbors touch externally.
This gives a sharp upper bound on tour length whose gap survives rounding the centers to integer points after scaling.
\end{abstract}
\maketitle
\section{A bound from disks}
A tour visits each point once and returns to the start. A Hamiltonian path omits the return edge.
We maximize the sum of Euclidean edge lengths. Crossings are allowed.

\begin{theorem}\label{main}
Finding a longest tour in the Euclidean plane is strongly NP-hard.
The same holds for a longest Hamiltonian path, with either two prescribed endpoints or free endpoints.
In each case the points can be distinct integer pairs with absolute coordinates at most $600001n^5$.
Here $n$ counts the points for tours and is one more than their number for paths.
Given also an integer $0<T\le1200000n^6$, it is NP-hard to distinguish
\[
  \mathrm{OPT}\ge T+40n\qquad\text{from}\qquad \mathrm{OPT}\le T-40n
\]
under the promise that one holds, where $\mathrm{OPT}$ is the maximum length.
\end{theorem}

Consider two intersecting disks. The distance between their centers is at most the sum of their radii.
Equality means external tangency.
\begin{center}
\begin{tikzpicture}[scale=.83]
\foreach \x/\d/\lab in {0/2/{Touch: equality},6/1.4/{Overlap: strict loss}}{
\begin{scope}[shift={(\x,0)}]
\draw (0,0) circle (1) (\d,0) circle (1);
\draw[thick] (0,0)--(\d,0);
\fill (0,0) circle (2pt) (\d,0) circle (2pt);
\node at (\d/2,-1.4) {\small \lab};
\end{scope}}
\end{tikzpicture}
\end{center}
If all pairs intersect, every tour of the centers has length at most twice the sum of the radii.
Indeed, each center has two incident edges. A tour attains the bound exactly when every consecutive pair touches externally.

\section{The question and the reduction}
Fekete asked in 1999 \cite{DO}, ``What is the complexity of the Maximum TSP for Euclidean distances in the plane?''
Barvinok, Fekete, Johnson, Tamir, Woeginger and Woodroofe stated Conjecture~30 \cite{BF}:
``The Maximum TSP for Euclidean distances in the plane is an NP-hard problem.''
Problem~49 of the Open Problems Project \cite{TOPP} asks:
``What is the complexity of finding a tour of maximum Euclidean length for a planar point set?''
Theorem~\ref{main} proves the conjecture and establishes NP-hardness in both questions. We make no claim about membership of the threshold problem in NP.

Fekete proved hardness in Euclidean three-space \cite{F}.
Barvinok et al.\ \cite{BF} gave polynomial algorithms for fixed polyhedral norms in fixed dimension.
The Euclidean unit circle is not polygonal, so those algorithms do not cover this case. We found no earlier statement of the planar Euclidean hardness result.

We start with a finite set of lattice points. Two vertices are neighbors exactly when they are one unit apart.
Our disks turn this adjacency test into equality in the length bound.
For example, the four corners of a unit square give four external contacts, one per side.
A tour that uses a diagonal loses length. To obtain a path, delete one corner.
We arrange that its two neighbors have the smallest remaining radii. They cost the least to leave as endpoints.

Section~\ref{grid} gives the reduction in four steps: preprocessing, the disks, the endpoints, and rounding with the threshold.

\section{Proof of Theorem~\ref{main}}\label{grid}
\subsection{Preprocessing}\label{prep}
Itai, Papadimitriou and Szwarcfiter prove that Hamiltonian circuit in grid graphs is NP-complete \cite[Theorem~2.1]{IPS}.
Their construction supplies coordinates. Lemma~2.2 of \cite{IPS} embeds the source graph in a rectangle of polynomial area.
The proof of their Theorem~2.1 constructs an induced grid graph at nine times the scale.
Thus we can start with a list of distinct lattice points and all unit edges.

Reject disconnected graphs, graphs with fewer than four vertices and graphs of minimum degree below two.
Indeed, a cycle is connected, and in a bipartite grid it needs at least four vertices, each of degree at least two.
On rejection substitute the union of the corner sets of $[0,1]^2$ and $[1,2]^2$.
This graph passes all three tests but has no Hamiltonian cycle: deleting the shared corner disconnects it.
Let $n$ count the vertices after substitution, if any. Each coordinate spans at most $n-1$, by a simple path joining its extremes.
Choose a vertex $o$ minimizing $x+y$.

\subsection{The disks}\label{disk}
Turn the grid so that each unit step changes both coordinates by one in absolute value. Set
\[
 r_i=(x_i-x_o)+(y_i-y_o)-2n,\qquad c_i=(x_i-x_o)-(y_i-y_o).
\]
Then $-2n\le r_i\le-2$ and $|c_i|\le2n$. Both coordinates have the same parity. Color vertex $i$ by $s_i=(-1)^{r_i}$.
For a pair $i,j$ put $z=r_i-r_j$ and $w=c_i-c_j$.
The original displacement is $((z+w)/2,(z-w)/2)$, so adjacency means $|z|=|w|=1$.

\begin{lemma}
There are rational centers $p_i$ and radii $P_i>9$, with coordinates and radii bounded in absolute value by $3000n^3$.
For distinct vertices the distance $D_{ij}=\|p_i-p_j\|_2$ exceeds both $1$ and $|P_i-P_j|$.
The loss $P_i+P_j-D_{ij}$ vanishes on grid edges and exceeds $1/(2n)$ otherwise.
\end{lemma}
\begin{proof}
For opposite colors, we want the loss to vanish precisely when two odd squares attain their minimum together.
We use a signed radius $S_i=s_iP_i$. Its difference across colors gives the sum of the radii in absolute value.
Set
\[
 h=8n,\quad \Lambda=4h^2-1,\quad d_i=h+s_i r_i,\quad t_i=s_i d_i,\quad q_i=s_i h-r_i.
\]
To factor the squared distance comparison, specify the sum and difference of $S_i$ and the horizontal coordinate.
Define $p_i=(X_i,Y_i)$ and $P_i=s_i S_i$ by
\[
 S_i+X_i=2\Lambda h^2/t_i,\quad S_i-X_i=2\Lambda c_i^2/t_i-2q_i,\quad Y_i=2\Lambda h c_i/t_i.
\]
Here $6n\le d_i\le10n$. With $\Delta f=f_i-f_j$, expansion gives
\[
 \Delta(1/t)\Delta(c^2/t)-(\Delta(c/t))^2
 =\frac{-c_i^2-c_j^2+2c_ic_j}{t_i t_j}.
\]
Also $\Delta(1/t)=-\Delta t/(t_it_j)$ and $\Delta t\Delta q=h^2(s_i-s_j)^2-z^2$.
Multiply the differences of the first two defining equations and subtract $(\Delta Y)^2$. This gives
\[
 (\Delta S)^2-D_{ij}^2=\frac{4\Lambda h^2}{t_it_j}
 \left[h^2(s_i-s_j)^2-z^2-\Lambda w^2\right].
\]
For size estimates put $H_i=\Lambda h^2/d_i$ and $u_i=c_i^2/h^2-(h^2-r_i^2)/(\Lambda h^2)$. Solving gives
\[
 p_i=s_iH_i(1-u_i,2c_i/h),\qquad P_i=H_i(1+u_i).
\]
Both terms in the difference defining $u_i$ lie in $[0,1/16]$.
Also $|2c_i/h|\le1/2$ and $10<H_i\le(256\cdot64/6)n^3$.
Multiplication by $15/16$ and $17/16$ gives the stated size bounds.
Write $A=H_i+H_j$. Then $|H_i-H_j|/A=|d_i-d_j|/(d_i+d_j)\le1/4$.

For opposite colors the horizontal distance is at least $15A/16$, whereas $|P_i-P_j|\le5A/16$.
Now $t_it_j=-d_id_j$. The choice $4h^2=1+\Lambda$ gives
\[
 (P_i+P_j)^2-D_{ij}^2=\frac{4\Lambda h^2}{d_id_j}
 \left[(z^2-1)+\Lambda(w^2-1)\right].
\]
Both differences $z,w$ are odd. The bracket is zero on edges and at least eight otherwise.
Thus $D_{ij}\le P_i+P_j$. Divide by $P_i+P_j+D_{ij}\le 2(17/16)A<3A$.
The loss on nonedges is at least $32/[3(d_i+d_j)]\ge32/(60n)>1/(2n)$.

For equal colors the horizontal and vertical distances are at most $5A/16$ and $A/2$.
Their sum is at most $13A/16$, leaving a loss of at least $2A/16>1/(2n)$.
Finally
\[
 D_{ij}^2-(P_i-P_j)^2=\frac{4\Lambda h^2}{d_id_j}(z^2+\Lambda w^2)
 \ge 4\Lambda\cdot64/100>1,
\]
since the integer pair $(z,w)$ is nonzero. This excludes containment and proves separation.
\end{proof}

\subsection{Choosing the endpoints}\label{ends}
For tours retain every center. For paths delete $o$ after constructing the disks.
Minimality of $x_o+y_o$ excludes both negative steps. Minimum degree forces both positive steps, to neighbors $a,b$.
Prescribe these two ends in the fixed case. Removing $o$ from a Hamiltonian grid cycle gives a spanning grid path from $a$ to $b$.
Reinserting $o$ between the ends closes any such path.

\begin{lemma}
The radii at $a,b$ are equal. Every other remaining radius exceeds theirs by more than one.
\end{lemma}
\begin{proof}
The two positive steps give $r=-2n+1$ and $c=\pm1$.
The largest denominator is $d_a=d_b=h+2n-1$: positive signs give $d<h$, and negative signs require odd $r$.
Write $P_i=\Lambda(h^2+c_i^2)/d_i+d_i-2h$.
Any other vertex with that denominator has the same $r$ but $|c_i|\ge3$ by parity and injectivity.
Its excess is at least $8\Lambda/d_a>1$. For smaller denominators the excess is at least
\[
 (d_a-d_i)\left(\frac{\Lambda h^2}{d_id_a}-1\right)-\frac{\Lambda}{d_a}
 \ge \Lambda\left(\frac{64}{100}-\frac1{6n}\right)-1>1,
\]
since $d_a-d_i\ge1$ and $n\ge4$.
\end{proof}

\subsection{Rounding and the threshold}\label{round}
Give each retained vertex weight $\beta_i=2$, except that for paths $\beta_a=\beta_b=1$. Put $B=\sum_i\beta_iP_i$.
Sum the losses over consecutive pairs, including closure only for cycles. Each radius enters as many times as the vertex degree.
Thus $B$ minus the length equals this sum for tours. For paths with ends $s,t$ add $P_s+P_t-P_a-P_b$ to the sum.
This correction vanishes for the intended endpoints and exceeds one otherwise.
Hence an order using only grid edges and the intended ends attains $B$. Every other order scores less than $B-1/(2n)$.

Multiply coordinates by $L=200n^2$ and round to nearest integers, breaking ties downward.
Each center moves at most $1/\sqrt2$, so separation greater than $L$ before rounding ensures distinct points.
Each edge length changes by less than two, hence each score by less than $2n$. Use the integer threshold
\[
 T=\sum_i\beta_i\lfloor LP_i\rfloor-50n.
\]
Since $\sum_i\beta_i\le2n$, we have $LB-52n<T\le LB-50n$.
The intended orders now score at least $LB-2n\ge T+48n$.
All others score below $LB-100n+2n<T-46n$.
Thus an optimal permutation decides grid Hamiltonicity by checking only adjacency and, for paths, endpoints.
No comparison of radical sums is needed.

The coordinate bound is $600000n^5+1/2\le600001n^5$.
The inequality $B>9$ ensures positivity of $T$, and $T\le 2nL\cdot3000n^3=1200000n^6$.
After translation each rational expression for a single disk uses a constant number of operations on integers of $O(\log n)$ bits.
We never compute $B$: we sum integers after taking floors. The output has polynomial size even in unary.
\qed

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the construction, the development and checking of the proofs, the literature search and the text.
The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.


\begin{thebibliography}{9}
\bibitem{BF} A. Barvinok, S. P. Fekete, D. S. Johnson, A. Tamir, G. J. Woeginger and R. Woodroofe,
\emph{The geometric maximum traveling salesman problem}, J. ACM 50 (2003), 641--664. \href{https://arxiv.org/abs/cs/0204024v2}{arXiv:cs/0204024v2}.
\bibitem{DO} E. D. Demaine and J. O'Rourke, \emph{Computational Geometry Column 37}, 1999. \href{https://arxiv.org/abs/cs/9908007}{arXiv:cs/9908007}.
\bibitem{F} S. P. Fekete, \emph{Simplicity and hardness of the maximum traveling salesman problem under geometric distances}, SODA, 1999.
\bibitem{IPS} A. Itai, C. H. Papadimitriou and J. L. Szwarcfiter, \emph{Hamilton paths in grid graphs}, SIAM J. Comput. 11 (1982), 676--686.
\bibitem{TOPP} The Open Problems Project, \emph{Problem 49: Planar Euclidean Maximum TSP}, 2003. \url{https://topp.openproblem.net/p49}.
\end{thebibliography}
\end{document}